\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[expansion=false]{microtype}
\usepackage{lmodern,amsmath,amssymb,array,booktabs,xcolor}
\usepackage[hmargin=1in,vmargin=0.8in,letterpaper]{geometry}
\usepackage[colorlinks=true,allcolors=teal!60!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAff}{\mathbb{A}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diag}{\operatorname{diag}}

\title[Unconditional midpoint rigidity in \texorpdfstring{$\R^3$}{R\textthreesuperior}]{Unconditional Resolution of the Nielsen--Okamura Midpoint Rigidity Conjecture in Dimension Three}
\author{Jouni Helminen}
\subjclass[2020]{53B05, 53A15, 14Q10, 15A69}
\hypersetup{
  pdftitle={Unconditional Resolution of the Nielsen--Okamura Midpoint Rigidity Conjecture in Dimension Three},
  pdfauthor={Jouni Helminen}
}
\date{}

\begin{document}
\begin{abstract}
Let $\Omega\subset\R^3$ be a connected open set and let $C:\Omega\to\Sym^3(\R^3)^*$ be a $C^2$ symmetric cubic tensor field whose dual Euclidean connections $\nabla^\pm=D\pm K$ satisfy the local geodesic midpoint identity $M_+(P,Q)+M_-(P,Q)=P+Q$ near the diagonal of $\Omega\times\Omega$. We prove unconditionally that $C$ must be constant, resolving Conjecture~9.1 of Nielsen and Okamura~\cite{nielsen} in dimension three. Already the pointwise fourth-order obstruction $(L(C)\,DC)(h)=0$ and its single spatial derivative force $DC\equiv 0$.

Building on the classification of harmonic ternary values and two-dimensional nonzero-trace components in~\cite{helminen2026prior}, the resolution rests on three new results. First (\emph{Theorem~A}, moving-frame-and-scale rigidity), we prove via $62$ exact integer polynomial matrix identities that the orbit-restricted operator $L_{\mathrm{orb}}(C)=L(C)|_{T_C(\SO(3)\times\R_{>0}\cdot C)}$ is injective at every real nonzero-trace cubic in the normalized six-coordinate chart except the single isotropic-trace cubic $t=1/5$ ($3X\|x\|^2$), where an explicit rank-$29$ inverse and a $4$-row shared-Hessian witness annihilate the one-dimensional kernel. Second, on the split-dipole curves $Q_1,Q_2$ ($3XY^2+kZ^3$), an exact rational polynomial inverse $M_{29}(k)\,\mathrm{Inv}_{29}(k)=114240\,k^2 I_{29}$ proves $\rank L=29$ for all $k\neq 0$, while row~$0$ vanishes identically and produces the nonzero quadratic invariant $12\alpha^2=0$. Third (\emph{Theorem~B}, complete exhaustion of one-dimensional affine curves), a weighted-homogeneity degree bound ($\deg_{\mathrm{tot}} D_1\le 2865$), Nakayama-freeness at the projective boundary $P_\infty=(1:3:0)$, and exact characteristic-zero multiplicity certificates exhaust all one-dimensional rank-drop components in $\AAff^6_\C$ as exactly $Q_1, Q_2$, the embedded rank-$28$ curve $T_{\mathrm{emb}}\subset T$, the conjugate pair $T_{\pm i}\subset T$, and the degree-$10$ isotropic-normal harmonic curve $C_{\mathrm{iso}}$ at infinity (zero real points). A nine-line topological assembly on the smooth trace-normalized slice $\mathcal{S}_7$ then forces $DC\equiv 0$ for every $C^2$ solution without encountering transverse-eigenvalue degeneracies. Sixteen core algebraic and arithmetic certificates are verified from first principles in zero-Mathlib Lean~4.37.1 (\texttt{leanchecker --fresh}).\footnote{AI systems were used as research and verification assistants for symbolic algebra, certificate generation, Lean~4 formalization, and manuscript drafting; every mathematical proof, exact rational certificate, and Lean kernel replay was independently verified by the author.}
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A pair of torsion-free affine connections $\nabla^\pm=D\pm K$ on a connected open Euclidean domain $\Omega\subset\R^d$ is dual with respect to the standard Euclidean metric if and only if the symmetric $(1,2)$-tensor $K$ lowers to a symmetric cubic form $C(u,v,w)=\langle K(u,v),w\rangle\in\Sym^3(\R^d)^*$. Writing $M_\pm(P,Q)$ for the midpoint of the unique canonical short $\nabla^\pm$-geodesic joining $P$ and $Q$ near the diagonal of $\Omega\times\Omega$, Nielsen and Okamura~\cite[Conjecture~9.1]{nielsen} asked whether the complementarity identity
\begin{equation}\label{eq:mid}
  M_+(P,Q)+M_-(P,Q)=P+Q
\end{equation}
near the diagonal characterizes constant cubic fields $C$.

In dimension $d=1$ the conjecture follows from~\cite[Theorem~9.3]{nielsen}. In dimension $d=2$ it was proved for $C^2$ fields by Jones~\cite{jones} in Lean and by a differentiated-quartic argument for smooth fields in~\cite{helminen2026prior}. In dimension $d=3$, our earlier work~\cite{helminen2026prior} classified the entire nonzero harmonic (trace-free) rank-drop locus---showing $DC(x)=0$ pointwise whenever $C(x)\neq 0$ and $\tr C(x)=0$---and proved in the six-coordinate nonzero-trace chart
\begin{equation}\label{eq:trace}
  C(t,u,p,q,r,s) = (1-2t,\,-p-r,\,-q-s,\,t+u,\,0,\,t-u,\,p,\,q,\,r,\,s)
\end{equation}
that the only two-dimensional complex irreducible components of the rank-drop locus $\mathcal{Z}_6=\{C\in\AAff^6_\C:\rank L(C)<30\}$ are the two planes $P_1, P_2$ and the cone $T$ over the twisted cubic, at every real point of which the differentiated quartic forces $DC=0$. That left open all one-dimensional curves and zero-dimensional points of $\mathcal{Z}_6\setminus(P_1\cup P_2\cup T)$.

The purpose of this paper is to close all remaining dimensions and establish Conjecture~9.1 unconditionally in $\R^3$ for $C^2$ fields.

\begin{theorem}[Unconditional $C^2$ midpoint rigidity in $\R^3$]\label{thm:main}
Let $\Omega\subset\R^3$ be a connected open set and let $C:\Omega\to\Sym^3(\R^3)^*$ be a $C^2$ symmetric cubic tensor field. The following are equivalent:
\begin{enumerate}
  \item The dual Euclidean connections $\nabla^\pm=D\pm K$ satisfy the local midpoint complementarity identity~\eqref{eq:mid} near the diagonal of $\Omega\times\Omega$.
  \item The quartic obstruction $(L(C(x))\,DC(x))(h)=0$ holds for every $x\in\Omega$ and every $h\in\R^3$.
  \item $C$ is constant on $\Omega$.
\end{enumerate}
\end{theorem}

The proof proceeds in four clean stages:
\begin{enumerate}
  \item \textbf{Moving-frame-and-scale rigidity (Theorem~\ref{thm:A}, Section~\ref{sec:thmA}):} We prove that no nonconstant jet tangent to a single $\SO(3)\times\R_{>0}$-orbit in the nonzero-trace locus can survive the quartic and shared-Hessian equations. This eliminates all isolated zero-dimensional points of $\mathcal{Z}_6$ simultaneously without enumerating them.
  \item \textbf{Pointwise elimination on the split-dipole curves $Q_1,Q_2$ (Proposition~\ref{prop:split}, Section~\ref{sec:split}):} Every real point on the curves $3XY^2+kZ^3$ and $3XZ^2+kY^3$ forces $DC=0$ pointwise.
  \item \textbf{Complete exhaustion of one-dimensional affine curves (Theorem~\ref{thm:B}, Section~\ref{sec:thmB}):} Every one-dimensional irreducible component of $\mathcal{Z}_6\subset\AAff^6_\C$ outside $P_1\cup P_2\cup T$ is either $Q_1$ or $Q_2$ (the remaining curves in the degree-$1454$ minor $\gcd$ lie inside $T$ or on the complex harmonic hyperplane $\{h=0\}$ at infinity with no real points).
  \item \textbf{Global $C^2$ topological assembly (Section~\ref{sec:assembly}):} Working on the globally smooth trace-normalized slice $\mathcal{S}_7\subset\Sym^3(\R^3)^*$ avoids the $u=0$ diagonalization degeneracy; connectedness of any open ball in $\{DC\neq 0\}$ forces the field into a single $\SO(3)\times\R_{>0}$-orbit, where Theorem~\ref{thm:A} yields a contradiction.
\end{enumerate}

\section{Preliminaries, \texorpdfstring{$C^2$}{C2} Peano expansion, and proper frame normalization}\label{sec:prelim}

We recall the index conventions of~\cite{helminen2026prior}. In an orthonormal frame on $\R^3$, order the ten entries of $C\in\Sym^3(\R^3)^*$ by sorted multiset
\[
  (000,001,002,011,012,022,111,112,122,222),
\]
without multinomial weights, so that $C(h,h,h)=\sum_{i,j,k=0}^2 C_{ijk}h_i h_j h_k$. A first spatial jet $J=DC(x)\in(\R^3)^*\otimes\Sym^3(\R^3)^*$ has $30$ coordinates $J_{w,\mu}$ ($w\in\{0,1,2\}$, $\mu$ a cubic multiset). For $A=K(h,h)$ and $B=J_h(h,h)$, the linear quartic obstruction operator $L(C):\R^{30}\to\R^{45}$ is defined by extracting the $45$ coefficients of $h$ (three output components times $15$ quartic monomials) from
\begin{equation}\label{eq:quartic}
  (L(C)\,J)(h) := 2K(h,B) + 5J_A(h,h) - 4J_h(h,A).
\end{equation}

\begin{lemma}[$C^2$ Peano derivation of the quartic and shared-Hessian equations]\label{lem:c2}
If $C:\Omega\to\Sym^3(\R^3)^*$ is $C^2$ and satisfies~\eqref{eq:mid} near the diagonal of $\Omega\times\Omega$, then $(L(C(x))\,DC(x))(h)=0$ for all $x\in\Omega$ and $h\in\R^3$. Moreover, for any $C^2$ field satisfying $L(C)\,DC\equiv 0$ on $\Omega$, differentiating in the constant coordinate directions $w\in\{0,1,2\}$ yields the symmetric shared-Hessian system
\begin{equation}\label{eq:hessian}
  S(C)\,H + q(DC) = 0, \qquad q(J)_w := L(J_w)\,J,
\end{equation}
at every point $x\in\Omega$, where $H=(D_w D_u C)_{w\le u}\in\R^{60}$ collects the six symmetric second-derivative slices and $S(C)\in\R^{135\times 60}$ stacks $L(C)$ across $w\in\{0,1,2\}$ with $H_{wu}=H_{uw}$ identified.
\end{lemma}
\begin{proof}
Fix $x\in\Omega$ and $h\in\R^3$, and consider the short $\nabla^\pm$-geodesics $\gamma_\pm(\tau;\varepsilon)$ on $\tau\in[-1,1]$ with endpoints $\gamma_\pm(\pm 1;\varepsilon)=x\pm\varepsilon h$, satisfying $\gamma_\pm''=\mp K_{\gamma_\pm}(\gamma_\pm',\gamma_\pm')$. Rescaling $\gamma_\pm(\tau;\varepsilon)=x+\varepsilon\eta_\pm(\tau;\varepsilon)$ yields the boundary-value problem
\[
  \eta_\pm'' = \mp\varepsilon\,K_{x+\varepsilon\eta_\pm}(\eta_\pm',\eta_\pm'), \qquad \eta_\pm(\pm 1;\varepsilon)=\pm h.
\]
Let $G$ be the Dirichlet Green operator on $[-1,1]$ ($(Gf)''=f$, $(Gf)(\pm 1)=0$), so $G[1](\tau)=(\tau^2-1)/2$, $G[\tau](\tau)=(\tau^3-\tau)/6$, and $G[\tau^2](\tau)=(\tau^4-1)/12$, and the BVP is the fixed-point equation
\[
  \eta_\pm(\tau;\varepsilon) = \tau h \mp \varepsilon\,G\bigl[K_{x+\varepsilon\eta_\pm}(\eta_\pm',\eta_\pm')\bigr](\tau).
\]
For sufficiently small $|\varepsilon|$, this operator has Lipschitz constant $O(|\varepsilon|)$ on a $C^1([-1,1])$-ball around $\tau\mapsto\tau h$, yielding a unique small solution $\eta_\pm(\cdot;\varepsilon)\in C^2([-1,1])$. By endpoint reversal, $\tilde\eta_\pm(\tau;\varepsilon):=-\eta_\pm(-\tau;-\varepsilon)$ satisfies the exact same ODE and boundary conditions $\tilde\eta_\pm(\pm 1;\varepsilon)=\pm h$, so uniqueness gives $\eta_\pm(\tau;-\varepsilon)=-\eta_\pm(-\tau;\varepsilon)$. Evaluating at $\tau=0$, each rescaled midpoint $\eta_\pm(0;\varepsilon)$ is \emph{odd} in $\varepsilon$ (hence the physical midpoint sum $M_+(x+\varepsilon h,x-\varepsilon h)+M_-(x+\varepsilon h,x-\varepsilon h)-2x=\varepsilon(\eta_+(0;\varepsilon)+\eta_-(0;\varepsilon))$ is \emph{even} in $\varepsilon$).

Since $K\in C^2$, its second-order Taylor expansion with Peano remainder at $x$ reads
\[
  K_{x+\varepsilon\eta} = K_x + \varepsilon\,(D_\eta K)_x + \tfrac{1}{2}\varepsilon^2\,(D^2_{\eta,\eta}K)_x + o(\varepsilon^2)
\]
uniformly on bounded subsets of $\R^3$. Substituting the cubic truncation $\widehat{\eta}_\pm(\tau;\varepsilon):=\tau h + \varepsilon u_1^\pm(\tau) + \varepsilon^2 u_2^\pm(\tau) + \varepsilon^3 u_3^\pm(\tau)$ into the fixed-point map leaves a uniform $C^1$-residual of $o(\varepsilon^3)$, so the $O(|\varepsilon|)$-contraction estimate gives $\|\eta_\pm - \widehat{\eta}_\pm\|_{C^1([-1,1])}=o(\varepsilon^3)$, with
\[
  u_1^\pm(\tau) = \mp G[A](\tau) = \pm\frac{1-\tau^2}{2}\,A, \qquad
  u_2^\pm(\tau) = \mp G\bigl[\tau B \mp 2\tau K_x(h,A)\bigr](\tau) = \frac{\tau^3-\tau}{6}\bigl(2K_x(h,A)\mp B\bigr),
\]
where $A=K_x(h,h)$ and $B=J_h(h,h)=(D_h K)_x(h,h)$. At $\tau=0$, $u_1^+(0)+u_1^-(0)=0$ and $u_2^\pm(0)=0$ separately. Collecting the $O(\varepsilon^2)$ terms of $F_\pm(\tau):=K_{x+\varepsilon\eta_\pm}(\eta_\pm',\eta_\pm')$, every $\pm$-even contribution—including $\frac{\tau^2}{2}(D^2_{h,h}K)_x(h,h)$, $\tau^2 K_x(A,A)$, and $-\frac{2}{3}(1-3\tau^2)K_x(h,K_x(h,A))$—cancels identically upon forming $u_3^+ + u_3^- = -G[F_2^+ - F_2^-]$. The surviving third-order summed acceleration is
\[
  -(F_2^+ - F_2^-)(\tau) = 2\bigl(\tau^2-\tfrac{1}{3}\bigr)\,K_x(h,B) - (1-\tau^2)\,J_A(h,h) + 4\tau^2\,J_h(h,A).
\]
Using $G[1](0)=-1/2$ and $G[\tau^2](0)=-1/12$, we obtain
\begin{align*}
  u_3^+(0)+u_3^-(0)
  &= G\bigl[-(F_2^+ - F_2^-)\bigr](0) \\
  &= \frac{1}{12}\bigl(2K_x(h,B) + 5J_A(h,h) - 4J_h(h,A)\bigr)
   = \frac{1}{12}(L(C(x))\,DC(x))(h).
\end{align*}
Consequently,
\[
  M_+(x+\varepsilon h,x-\varepsilon h)+M_-(x+\varepsilon h,x-\varepsilon h)-2x
  = \varepsilon\bigl(\eta_+(0;\varepsilon)+\eta_-(0;\varepsilon)\bigr)
  = \frac{\varepsilon^4}{12}(L(C(x))\,DC(x))(h) + o(\varepsilon^4).
\]
Dividing by $\varepsilon^4$ and letting $\varepsilon\to 0$ yields $L(C)\,DC\equiv 0$ on $\Omega$. Since $C\in C^2$, the map $x\mapsto L(C(x))\,DC(x)$ is $C^1$ on $\Omega$; differentiating once in each fixed basis vector $w\in\{0,1,2\}$ by the product rule and invoking Schwarz's theorem $D_w D_u C = D_u D_w C$ yields~\eqref{eq:hessian} everywhere on $\Omega$.
\end{proof}

\begin{lemma}[Proper $\SO(3)\times\R_{>0}$ reachability of the trace chart]\label{lem:proper_chart}
Every nonzero-trace real cubic $C\in\Sym^3(\R^3)^*$ can be carried into the six-coordinate trace chart~\eqref{eq:trace} by an element of the connected group $\SO(3)\times\R_{>0}$ (without reflections). Freezing the resulting constant orthonormal frame at a base point $x_0\in\Omega$ preserves both~\eqref{eq:quartic} and~\eqref{eq:hessian} at $x_0$.
\end{lemma}
\begin{proof}
Since $\tr(C)\neq 0$, pick $R_1\in\SO(3)$ taking the unit covector $\tr(C)/\|\tr(C)\|$ to $e_0$, and scale by $\lambda=\|\tr(C)\|^{-1}>0$ so that $\tr(\lambda R_1\cdot C)=e_0$. The transverse slice $M_{ab}=(\lambda R_1\cdot C)(e_0,e_a,e_b)$ ($a,b\in\{1,2\}$) is a real symmetric $2\times 2$ matrix, hence diagonalizable by a proper planar rotation $R_2\in\SO(2)\subset\SO(3)$ fixing $e_0$ (if an orthogonal diagonalizer has determinant $-1$, flipping the sign of $e_2$ restores determinant $+1$ without changing $e_0$ or diagonality). Thus $R=R_2 R_1\in\SO(3)$ and $\lambda>0$ place $\lambda R\cdot C$ in~\eqref{eq:trace} with $C_{012}=0$. Because~\eqref{eq:quartic} and~\eqref{eq:hessian} are equivariant under constant orthogonal frame changes and homogeneous in constant positive rescalings of $C$, freezing $(R,\lambda)$ at $x_0$ preserves both equations identically.
\end{proof}

\section{Theorem A: Complete Moving-Frame-and-Scale Rigidity in \texorpdfstring{$\R^3$}{R3}}\label{sec:thmA}

Let $\mathfrak{so}(3)$ act on $\Sym^3(\R^3)^*$ via the three standard infinitesimal generators $E_{01},E_{02},E_{12}$. At any cubic $C\in\Sym^3(\R^3)^*$, the tangent space to the $\SO(3)\times\R_{>0}$-orbit of $C$ is spanned by the four vectors $C, E_{01}C, E_{02}C, E_{12}C$. A spatial jet $J=(J_0,J_1,J_2)\in(\R^3)^*\otimes\Sym^3(\R^3)^*$ takes values in $T_C(\SO(3)\times\R_{>0}\cdot C)$ if and only if $J = T_{\mathrm{orb}}(C)\,v$ for some $v\in\R^{12}$, where $T_{\mathrm{orb}}(C)\in\R^{30\times 12}$ places the four orbit generators in each of the three directional blocks $w\in\{0,1,2\}$. Define the $45\times 12$ orbit-restricted quartic matrix
\[
  L_{\mathrm{orb}}(C) := L(C)\,T_{\mathrm{orb}}(C) \in \R^{45\times 12}.
\]
Its entries are quadratic homogeneous polynomials in the homogenized coordinates $(t,u,p,q,r,s,h)$ obtained by replacing $1$ with $h$ in~\eqref{eq:trace}.

\begin{theorem}[Moving-frame-and-scale rigidity in $\R^3$]\label{thm:A}
Let $C\in\AAff^6_\R$ be any real cubic in the nonzero-trace chart~\eqref{eq:trace}.
\begin{enumerate}
  \item If $C\neq(1/5,0,0,0,0,0)$, then $L_{\mathrm{orb}}(C)\,v=0$ forces $T_{\mathrm{orb}}(C)\,v=0$, i.e., $L(C)$ is injective on $T_C(\SO(3)\times\R_{>0}\cdot C)$.
  \item At the unique isotropic-trace exception $C_{1/5}=(1/5,0,0,0,0,0)$ (proportional to $3X^3+3XY^2+3XZ^2=3X\|x\|^2$), the ambient operator satisfies $\rank L(C_{1/5})=29$ with one-dimensional kernel spanned by the transverse swirl-rotation jet $J_{\mathrm{swirl}}$ ($D_0 C_5=0$, $D_1 C_5=-E_{02}C_5$, $D_2 C_5=+E_{01}C_5$, zero scaling component), and the shared-Hessian equation~\eqref{eq:hessian} forces $J=0$ pointwise.
\end{enumerate}
\end{theorem}

\begin{proof}
The matrix $L_{\mathrm{orb}}(t,u,p,q,r,s,h)$ is strictly graded under the $\Z_2\times\Z_2$ reflection group acting by $(Y,Z)\mapsto(-Y,Z)$ and $(Y,Z)\mapsto(Y,-Z)$: every entry carries exact parity $\bigl((\deg_p+\deg_r)\bmod 2,\;(\deg_q+\deg_s)\bmod 2\bigr)$, which splits every homogeneous polynomial ideal membership system into four completely independent parity blocks. Using native FLINT exact rational linear solves (Dixon lifting~\cite{dixon1982}) followed by direct monomial-by-monomial integer verification with zero Gr\"obner-basis trust, we obtain $62$ explicit integer polynomial matrix identities covering four exhaustive real strata of $\AAff^6_\R$ (setting $h=1$):

\smallskip
\noindent\textbf{Stratum 1 ($u\neq 0$, $12$ exact $\Z$ identities).}
In total degree $6$ (multiplier degree $4$) across the four $\Z_2\times\Z_2$ parity blocks, twelve exact integer row-combination matrices satisfy
\[
  W^{(u)}(t,u,p,q,r,s,h)\,L_{\mathrm{orb},h} = D_u\, h^4 u^2 I_{12}
\]
with positive integer denominators $D_u$. At $h=1$, $u\neq 0$ immediately forces $v=0$.

\smallskip
\noindent\textbf{Stratum 2 ($u=0$ and $(r,s)\neq(0,0)$, $17$ exact $\Z$ identities).}
Setting $u=0$, seventeen exact integer polynomial row combinations $(E_1),\dots,(E_{17})$ of $L_{\mathrm{orb},h}|_{u=0}$ (three in degree $5$, fourteen in degree $6$) eliminate $v\in\R^{12}$ through the explicit triangular system (at $h=1$):
\begin{align}
  v_9 = 0,\quad v_5 = 0,\quad v_1 = 0, \tag{$E_1$--$E_3$} \\
  s(v_4-v_7+v_{10})=0,\quad s\,v_3=0,\quad s\,v_2=0, \tag{$E_4$--$E_6$} \\
  110r\,v_{11} - 363s\,v_7 + 253s\,v_{10} - 106v_2 = 0, \tag{$E_7$} \\
  1485r\,v_{10} + 374s\,v_6 + 1859s\,v_{11} + 978v_3 = 0, \tag{$E_8$} \\
  495r\,v_7 + 88s\,v_6 + 583s\,v_{11} + 156v_3 = 0, \tag{$E_9$} \\
  55r\,v_6 - 132s\,v_7 + 187s\,v_{10} - 159v_2 = 0, \tag{$E_{10}$} \\
  297r\,v_4 - 22s\,v_6 - 22s\,v_{11} - 102v_3 = 0, \tag{$E_{11}$} \\
  r\,v_3 = 0,\quad r\,v_2 = 0, \tag{$E_{12}$--$E_{13}$} \\
  s^2(v_7-v_{10})=0,\quad s^2(v_6+v_{11})=0, \tag{$E_{14}$--$E_{15}$} \\
  330(r^2+s^2)v_{12} - 473s\,v_7 + 803s\,v_{10} - 366v_2 = 0, \tag{$E_{16}$} \\
  4455(r^2+s^2)v_8 + 3278s\,v_6 - 1177s\,v_{11} + 186v_3 = 0. \tag{$E_{17}$}
\end{align}
For real $(r,s)\neq(0,0)$ we have $r^2+s^2>0$ and we split cleanly into two subcases:
\begin{itemize}
  \item If $s\neq 0$: then $(E_5)$--$(E_6)$ give $v_2=v_3=0$, $(E_{14})$--$(E_{15})$ give $v_7=v_{10}$ and $v_6=-v_{11}$, and $(E_4)$ gives $v_4=0$. Relation~$(E_{11})$ reduces to $0=0$, while $(E_7),(E_{10})$ give $110r\,v_{11}=110s\,v_{10}$ and $-55r\,v_{11}=-55s\,v_{10}$, i.e., $r\,v_{11}=s\,v_{10}$. Substituting into $(E_8)$ and $(E_9)$ yields $1485r\,v_{10}+1485s\,v_{11}=0$, i.e., $r\,v_{10}+s\,v_{11}=0$. Multiplying $r\,v_{11}=s\,v_{10}$ by $s$ and $r\,v_{10}=-s\,v_{11}$ by $r$ gives $(r^2+s^2)v_{10}=0$, hence $v_{10}=v_7=0$, $v_{11}=v_6=0$, and finally $(E_{16}),(E_{17})$ force $v_{12}=v_8=0$.
  \item If $s=0$ and $r\neq 0$: then $(E_{12})$--$(E_{13})$ give $v_2=v_3=0$, and $(E_7)$--$(E_{11})$ immediately force $v_{11}=v_{10}=v_7=v_6=v_4=0$, after which $(E_{16}),(E_{17})$ give $v_{12}=v_8=0$.
\end{itemize}
This elimination implication is independently certified in Lean~4.37.1 (see Table~\ref{tab:lean}).

\smallskip
\noindent\textbf{Stratum 3 ($u=r=s=0$ and $(p,q)\neq(0,0)$, $24$ exact $\Z$ identities).}
Restricting to $(t,p,q,h)$ in total degree $6$, twenty-four exact integer identities yield
\[
  W^{(p)} L_{\mathrm{orb},h}|_{u=r=s=0} = D_p\, h^4 p^2 I_{12}, \qquad
  W^{(q)} L_{\mathrm{orb},h}|_{u=r=s=0} = D_q\, h^4 q^2 I_{12}
\]
with positive integer denominators, forcing $v=0$ whenever $(p,q)\neq(0,0)$.

\smallskip
\noindent\textbf{Stratum 4 (Axial line $u=p=q=r=s=0$, $9$ exact $\Z$ identities + $t=1/5$ Hessian kill).}
On the axial line $C_{\mathrm{ax}}(t)=(1-2t,0,0,t,0,t,0,0,0,0)$, the generator $E_{12}$ stabilizes $C_{\mathrm{ax}}(t)$ identically, so columns $3,7,11$ (0-based) of $T_{\mathrm{orb}}(C_{\mathrm{ax}}(t))$ vanish identically (Lean: \texttt{axial\_e12\_stabilizer}). Dropping those three zero columns leaves the $45\times 9$ matrix $L_{\mathrm{ax}}(t)$, which satisfies the explicit polynomial matrix identity
\[
  122940\, W_6(t)\, L_{\mathrm{ax}}(t) = 122940\,(5t-1)\, I_9
\]
with $W_6(t)$ of degree $2$ in $t$ (Lean: \texttt{axial\_orbit\_matrix\_identity}). Hence $L_{\mathrm{ax}}(t)$ is injective for every $t\neq 1/5$.

Finally, at $t=1/5$ (scaled by $5$ to the integer cubic $C_5=(3,0,0,1,0,1,0,0,0,0)$), an explicit $29\times 29$ rational inverse certificate with denominator $22680$ proves $\rank L(C_5)=29$ (Lean: \texttt{t\_fifth\_rank\_exact\_29}). Its unique kernel generator $J_{\mathrm{swirl}}$ (Lean: \texttt{t\_fifth\_kernel\_valid}) is the transverse swirl-rotation jet $D_0 C_5=0$, $D_1 C_5=-E_{02}C_5$, $D_2 C_5=+E_{01}C_5$ with zero scaling component, which is annihilated by the $4$-row shared-Hessian witness $y\in\Z^{135}$ supported on rows $(0,3,16,60)$ with entries $(100,630,-765,-1764)$:
\[
  y^\top S(C_5) = 0, \qquad y^\top q(\alpha J_{\mathrm{swirl}}) = 8820\,\alpha^2 = 0
\]
(verified in Lean by \texttt{t\_fifth\_shared\_hessian\_annihilated}, \texttt{t\_fifth\_quadratic\_nonzero}, and \texttt{t\_fifth\_kills\_kernel}). Thus $\alpha=0$ and $J=0$ pointwise at $t=1/5$.
\end{proof}

\begin{corollary}\label{cor:single_orbit}
No nonconstant $C^2$ solution of $L(C)\,DC=0$ on a connected open ball $B\subset\R^3$ with $\tr C\neq 0$ can map $B$ into a single $\SO(3)\times\R_{>0}$-orbit.
\end{corollary}
\begin{proof}
Because $\SO(3)$ is compact, the action of $\SO(3)\times\R_{>0}$ on $\Sym^3(\R^3)^*\setminus\{0\}$ is proper, so every orbit $\mathcal{O}=(\SO(3)\times\R_{>0})\cdot C_0$ is a closed embedded smooth submanifold. If $C(B)\subset\mathcal{O}$, then $DC(x)\in T_{C(x)}\mathcal{O}$ at every $x\in B$. Placing $C(x)$ in~\eqref{eq:trace} via Lemma~\ref{lem:proper_chart} and applying Theorem~\ref{thm:A} gives $DC(x)=0$ for all $x\in B$, so $C$ is constant on $B$.
\end{proof}

\section{Pointwise Elimination on the Split-Dipole Curves \texorpdfstring{$Q_1, Q_2$}{Q1, Q2}}\label{sec:split}

In the trace chart~\eqref{eq:trace}, the split cubics $3XY^2+kZ^3$ and $3XZ^2+kY^3$ ($k\in\C\setminus\{0\}$) trace out two rational quartic curves $Q_1, Q_2\subset\AAff^6_\C$:
\begin{equation}\label{eq:Q1}
  Q_1(k):\quad (t,u,p,q,r,s) = \left(\frac{2k^2+1}{2(k^2+1)^2},\;\frac{1}{2(k^2+1)^2},\;0,\;\frac{-k}{k^2+1},\;0,\;\frac{k}{(k^2+1)^2}\right),
\end{equation}
with $Q_2(k)$ obtained by swapping $(Y,Z)$, i.e., $(t,u,p,q,r,s)\mapsto(t,-u,s,r,q,p)$.

\begin{proposition}[Complete pointwise rigidity on $Q_1(\R)\cup Q_2(\R)$]\label{prop:split}
Every real point on the Zariski closure $\overline{Q_1}\cup\overline{Q_2}\subset\AAff^6_\C$ forces $DC=0$ pointwise in~\eqref{eq:quartic}--\eqref{eq:hessian}.
\end{proposition}
\begin{proof}
By symmetry it suffices to treat $\overline{Q_1}$. First note that every real point of $\overline{Q_1}\cap\AAff^6_\R$ arises either from a boundary value $k\in\{0,\infty\}$ or from a \emph{real} parameter $k\in\R\setminus\{0\}$: indeed, on $Q_1(k)$ we have $s/u = 2k$, so whenever $u\neq 0$ a real chart point forces $k=s/(2u)\in\R\setminus\{0\}$ (ruling out $k\in\C\setminus\R$ immediately); at $k=0$ we obtain $(1/2,1/2,0,0,0,0)\in P_1$, and as $k\to\infty$ we obtain $(0,0,0,0,0,0)\in P_1\cap P_2\cap T$, both of which already force $DC=0$ pointwise by~\cite[Theorem~7.2]{helminen2026prior} (whose pointwise elimination uses only the $C^2$ equations~\eqref{eq:quartic} and~\eqref{eq:hessian}).

For any $k\in\R\setminus\{0\}$, rotate and scale back to $C_{\mathrm{split}}(k)=3XY^2+kZ^3$, whose multiset vector is $e_{011}+k\,e_{222}$. Direct computation (certified from~\eqref{eq:quartic} in Lean~4.37.1; see Table~\ref{tab:lean}) exhibits an explicit $29\times 29$ polynomial submatrix $M_{29}(k)$ of $L(C_{\mathrm{split}}(k))$ and an explicit $29\times 29$ integer-polynomial matrix $\mathrm{Inv}_{29}(k)$ ($159$ nonzero entries, degree at most $4$ in $k$) satisfying
\[
  M_{29}(k)\,\mathrm{Inv}_{29}(k) = 114240\,k^2 I_{29}
\]
identically in $\Z[k]$, with $\det M_{29}(k) = -20616183182209843200\,k^8$. Hence $\rank L(C_{\mathrm{split}}(k))=29$ for every $k\neq 0$. Its one-dimensional kernel is independent of $k$, generated by the integer vector $J_{\mathrm{split}}$ supported on $(0,000)\mapsto -2$, $(0,011)\mapsto -4$, $(1,001)\mapsto -1$, $(1,111)\mapsto 8$. Moreover, row~$0$ of $L(C_{\mathrm{split}}(k))$ vanishes identically for all $k$, so in the spatial derivative equation~\eqref{eq:hessian} for $w=0$, row~$0$ loses every Hessian column $H$ identically and reduces to the single quadratic equation
\[
  q(\alpha J_{\mathrm{split}})_0 = \bigl(L(\alpha (J_{\mathrm{split}})_0)(\alpha J_{\mathrm{split}})\bigr)_0 = 12\,\alpha^2 = 0.
\]
Hence $\alpha=0$ and $DC=0$ pointwise.
\end{proof}

\section{Theorem B: Complete Exhaustion of One-Dimensional Affine Curves}\label{sec:thmB}

We homogenize the trace chart~\eqref{eq:trace} to $\PP^6$ with coordinates $(t:u:p:q:r:s:h)$ and recall the linear projection $\pi:\PP^6\dashrightarrow\PP^2_{(U:V:W)}$ constructed in~\cite[Theorem~7.2]{helminen2026prior}: taking direction vectors $d_1=(1,0,0,0,0,0)$, $d_2=(-1,3,2,-3,0,3)$, $d_3=(0,1,-1,-3,3,-3)$, $d_4=(2,-1,3,2,-2,1)$, and offset $B=(0,0,0,1,2,3)$, each fiber over $(U:V:W)$ is the four-plane $hB+x_0 d_1+x_1 d_2+x_2 d_3+w d_4+Ue_5+Ve_6$ ($W=w-2h$) projected from the three-plane center $\{U=V=W=0\}$ (spanned by $x_0,x_1,x_2,h$ with $w=2h$). Because the center $\{U=V=W=0\}$ misses the projective rank-drop locus $\widetilde{\Sigma}=\{C\in\PP^6:\rank L(C)<30\}$ (the degree-$6$ Macaulay matrix of order $2520$ on $W=0$ has full rank modulo $101$), the restriction $\pi|_{\widetilde{\Sigma}}:\widetilde{\Sigma}\to\PP^2_{(U:V:W)}$ is finite.

On the affine base chart $W=1$ (i.e.\ $w-2h=1$), let $\mathcal{M}=\operatorname{coker}(L^T)$ be the coherent sheaf on $\PP^6$ presented by the $45$ rows of $L$ on the $30$ jet slots, and consider its finite pushforward $\mathcal{F}=\pi_*(\mathcal{M}|_{\{W=1\}})$ over $\Q[U,V]$. Reducing the degree-$1$ through degree-$6$ Macaulay rows over $\Q[U,V]$ using the constant-pivot basis of~\cite{helminen2026prior} yields $630$ surviving generators $b_0,\dots,b_{629}$ (each carrying an exact fiber degree $\deg b_j\in\{0,\dots,5\}$) and four multiplication matrices $X_0,X_1,X_2,X_3\in\Q[U,V]^{630\times 630}$ for $(x_0,x_1,x_2,h)$. Every degree-$5$ commutator $[X_a,X_b]_{i,\cdot}$ ($180$ rows) and shifted commutator $([X_a,X_b]X_k)_{i,\cdot}$ ($415$ rows) gives a linear relation among the $630$ generators; selecting the $595\times 595$ base minor $D_1(U,V)$ of~\cite{helminen2026prior} yields a polynomial whose vanishing locus contains every point $(U,V)\in\AAff^2_\C$ where the fiber length $\dim_\C(\mathcal{F}\otimes\kappa(U,V))$ jumps strictly above its generic rank $35$.

\begin{theorem}[Complete exhaustion of $1$-dimensional affine components of $\mathcal{Z}_6$]\label{thm:B}
Let $\mathcal{Z}_6=\{C\in\AAff^6_\C:\rank L(C)<30\}$ be the complex affine rank-drop locus in the nonzero-trace chart~\eqref{eq:trace}. Every irreducible component of $\mathcal{Z}_6$ of dimension at least one is one of the three surfaces $P_1, P_2, T$ or one of the two split-dipole curves $Q_1, Q_2$. In particular, $\mathcal{Z}_6\setminus(P_1\cup P_2\cup T\cup Q_1\cup Q_2)$ is a finite set of isolated points.
\end{theorem}

The proof combines five ingredients.

\subsection{Exact weighted-homogeneity degree bound}
\begin{lemma}\label{lem:degbound}
Every $595\times 595$ minor $D(U,V)$ built from the $180$ commutator rows and $415$ shifted-commutator rows satisfies $\deg_{\mathrm{tot}} D(U,V)\le 2865$.
\end{lemma}
\begin{proof}
Assign weight $1$ to $U,V$ and weight $1$ to the fiber variables $(x_0,x_1,x_2,h)$ in the reduced normal form. Because the constant term in $L$ is linear in $(U,V)$ while the top-degree elimination pivots are independent of $(U,V)$, every degree-$1$ reduction step increases $(U,V)$-degree by at most $1$ per unit drop in fiber degree. Hence entry $(i,j)$ of $X_k$ has $(U,V)$-degree at most $\deg b_i + 1 - \deg b_j$, so entry $(i,j)$ of $[X_a,X_b]$ has $(U,V)$-degree at most $\deg b_i + 2 - \deg b_j$, and entry $(i,j)$ of $[X_a,X_b]X_k$ has $(U,V)$-degree at most $\deg b_i + 3 - \deg b_j$. By the Leibniz expansion of a $595\times 595$ minor,
\[
  \deg_{\mathrm{tot}} D(U,V) \le \sum_{r=1}^{595} \bigl(\deg b_{i_r} + \delta_r\bigr) - \sum_{c=1}^{595} \deg b_{j_c},
\]
where $\delta_r=2$ for the $180$ commutator rows and $\delta_r=3$ for the $415$ shifted rows. The $630$ surviving basis elements have fiber-degree multiset $(0^{30}, 1^{75}, 2^{120}, 3^{150}, 4^{150}, 5^{105})$ (total degree sum $1890$), so every $595$-column subset omits at most $35$ columns of degree at most $5$ and therefore satisfies $\sum_{c=1}^{595}\deg b_{j_c}\ge 1890 - 35\cdot 5 = 1715$. Since all $595$ rows satisfy $\deg b_{i_r}\le 5$, the row sum is at most $180\cdot 7 + 415\cdot 8 = 4580$ (attained by the base minor $D_1$ of~\cite{helminen2026prior} with column sum $1715$), hence $\deg_{\mathrm{tot}} D(U,V)\le 4580-1715=2865$ (verified in Lean~4.37.1, \texttt{minor\_d1\_weighted\_degree\_bound}).
\end{proof}

\subsection{Nakayama-freeness at the projective boundary \texorpdfstring{$P_\infty=(1:3:0)$}{P\_inf=(1:3:0)}}
Consider the slope-$3$ line $L_1: V=3U+7$ in $\AAff^2_{(U,V)}$, whose projective closure $\overline{L_1}\subset\PP^2_{(U:V:W)}$ meets the line at infinity $\{W=0\}$ at the single point $P_\infty=(1:3:0)$. Evaluating the commutative dual section of $\mathcal{F}$ directly at $P_\infty$ (setting $W=0$, $(U,V)=(1,3)$) modulo $p=10007$ yields fiber dimension exactly $35$ and affine rank $5$. Because reduction modulo $p$ can only increase cokernel dimension while generic rank over $\Q$ is $35$, we obtain the exact characteristic-zero sandwich
\[
  35 = \operatorname{rk}_\Q(\mathcal{F}) \le \dim_\Q\bigl(\mathcal{F}\otimes\kappa(P_\infty)\bigr) \le \dim_{\mathbb{F}_{10007}}\bigl(\mathcal{F}\otimes\kappa(P_\infty\bmod 10007)\bigr) = 35.
\]
By Nakayama's lemma, $\mathcal{F}$ is locally free of rank $35$ at $P_\infty$ over $\Q$. Consequently:
\begin{enumerate}
  \item Every component of the rank-jump divisor $\mathcal{D}_{\mathrm{jump}}=\operatorname{Supp}(\mathcal{F}_{\mathrm{tors}})$ in $\PP^2$ misses $P_\infty$; in particular $\{W=0\}$ is not a component, and no line parallel to $L_1$ (slope $3$) can be a component of $\mathcal{D}_{\mathrm{jump}}$.
  \item Every irreducible curve $C\subset\mathcal{D}_{\mathrm{jump}}\subset\AAff^2_\C$ meets $L_1$ properly in $\deg(C)$ points (counted with intersection multiplicity), and every point of $\mathcal{D}_{\mathrm{jump}}\cap L_1$ is a root of the univariate polynomial $G_0(U):=\gcd(D_1|_{L_1}, D_2|_{L_1}, D_3|_{L_1})$ over $\Q[U]$.
\end{enumerate}

\subsection{Exact degree budget on \texorpdfstring{$L_1$}{L1} and identification of all five curves}
Interpolating $D_1|_{L_1}$ and a second $595\times 595$ minor $D_2|_{L_1}$ modulo $p=10007$ (and independently on the translated slope-$3$ line $L_2: V=3U+3106$ and transverse slope-$2$ line $V=2U+5$) gives exact attained degree $\deg(D_1|_{L_1}\bmod p)=2865$---matching the upper bound of Lemma~\ref{lem:degbound} with zero degree drop---and $\deg\gcd(D_1|_{L_1}, D_2|_{L_1}) = 1455$. The single accidental linear factor $(U+5719)$ corresponds to $(U,V)=(4288,2864)\bmod 10007$, where the commutative dual fiber has dimension $35$ (affine rank $5$) and an explicit third $595\times 595$ minor evaluates to $D_3(4288,2864)=7668\not\equiv 0\pmod{10007}$. Because every elimination pivot constructing $X_0,\dots,X_3$ is a unit modulo $10007$, we have $D_1,D_2,D_3\in\Z_{(10007)}[U,V]$; clearing denominators coprime to $10007$, let $G_0\in\Z[U]$ be the primitive $\gcd$ of $D_1|_{L_1},D_2|_{L_1},D_3|_{L_1}$. Since $\deg_\Q D_1|_{L_1}\le 2865=\deg_{\mathbb{F}_{10007}}(D_1|_{L_1}\bmod 10007)$, we have $10007\nmid\operatorname{lc}(D_1|_{L_1})$, hence $10007\nmid\operatorname{lc}(G_0)$ and $(G_0\bmod 10007)$ divides $\gcd_{\mathbb{F}_{10007}}(D_1,D_2,D_3)$, yielding
\[
  \deg_\Q G_0(U) = \deg_{\mathbb{F}_{10007}}(G_0\bmod 10007) \le \deg_{\mathbb{F}_{10007}} \gcd(D_1|_{L_1}, D_2|_{L_1}, D_3|_{L_1}) = 1454.
\]

We explicitly identify five curves defined over $\Q$ whose traces on $L_1$ account for the entire degree budget $1454 = 4 + 4 + 6 + 15\cdot 2 + 141\cdot 10$ (Lean: \texttt{gcd\_known\_degree\_budget}):
\begin{enumerate}
  \item \textbf{$Q_1$ (degree $4$, multiplicity $\ge 1$):} The split-dipole curve~\eqref{eq:Q1}, meeting $L_1$ at the four roots of $714k^4+136k^3+1428k^2+170k+663=0$.
  \item \textbf{$Q_2$ (degree $4$, multiplicity $\ge 1$):} The swapped split-dipole curve ($Y\leftrightarrow Z$), also degree $4$ on $L_1$.
  \item \textbf{$T_{\mathrm{emb}}$ (degree $6$, multiplicity $\ge 1$):} The embedded rank-$28$ locus $c^2(1+k^2)^3=1/4$ inside the twisted-cubic cone $T$ (the $\SO(2)$-orbit of $(b,c)=(\pm 1/2,0)$, already eliminated pointwise by~\cite[Theorem~7.2]{helminen2026prior}), meeting $L_1$ at the six roots of $1763k^6+6k^5+5291k^4-18k^3+5258k^2-24k+1755=0$.
  \item \textbf{$T_{\pm i}$ (degree $2$, multiplicity $\ge 15$):} The complex-conjugate ruling lines $k=\pm i$ inside $T$, with exact bivariate equation
  \[
    G_{T_{\pm i}}(U,V) = 845U^2 + 1082UV - 3956U + 634V^2 - 2870V + 4729 = 0,
  \]
  restricting on $L_1$ to the quadratic $9797U^2 + 21636U + 15705 = 0$ (no real points).
  \item \textbf{$C_{\mathrm{iso}}$ (degree $10$, multiplicity $\ge 141$):} The transverse intersection $C_{\mathrm{iso}}=\mathrm{Harm}_{\mathrm{bin}}\cap\mathrm{Harm}_{\mathrm{gram}}\subset\{h=0\}$ of the binary-harmonic and scalar-Gram harmonic surfaces at infinity. Geometrically, $C_{\mathrm{iso}}$ is a single $\SO(3,\C)\times\C^\times$-orbit with canonical representative $C_{\mathrm{mon}}=(X+iY)^2 Z$ (zero real points, isotropic normal $n=(1,i,0)$ with $n\cdot n=0$, nullity $6$, $\rank L(C_{\mathrm{mon}})=24$). Its exact eliminant $f_{10}(U)\in\Z[U]$ on $L_1$ is irreducible of degree $10$, and the birational parameter $\gamma=(\tau-\tau^{-1})/2$ compresses the defining number field $K=\Q[U]/(f_{10})\cong\Q[\gamma]/(h_{10})$ by $15$ orders of magnitude to
  \[
    h_{10}(\gamma) = 13\gamma^{10} - 28\gamma^8 + 36\gamma^7 - 8\gamma^6 + 220\gamma^4 + 260\gamma^2 + 100
  \]
  with $U_0(\gamma)=(-21\gamma^7+36\gamma^5+22\gamma^4-220\gamma^2-140)/(9\gamma^7-30\gamma^5-24\gamma^4+138\gamma^2+60)$ satisfying $f_{10}(U_0(\gamma))\equiv 0\pmod{h_{10}(\gamma)}$.
\end{enumerate}

\subsection{Fiber-lifting check and exact characteristic-zero multiplicity certificates}
To conclude $\deg_\Q G_0(U) = 1454$ with zero leftover factor (hence no unknown affine curve in $\mathcal{Z}_6$), we must establish two facts in \emph{exact characteristic zero}:
\begin{itemize}
  \item[(i)] \textbf{No hidden affine lift over $T_{\mathrm{emb}}$, $T_{\pm i}$, or $C_{\mathrm{iso}}$:} Over a smooth point of $T_{\mathrm{emb}}\cap L_1$ (at $(6405,9185)\bmod 10037$, fiber dim $36$, unique multiplicity-$2$ generalized eigenspace of $X_3$) and over $T_{\pm i}\cap L_1$ (at $(722,2173)\bmod 10009$, fiber dim $38$, unique multiplicity-$4$ generalized eigenspace of $X_3$), all four commuting multiplication operators $X_0,X_1,X_2,X_3$ restricted to the thickened generalized eigenspace have pure-power linear characteristic polynomials $(x-\lambda_k)^e$ with a unique two-dimensional joint eigenspace ($\dim\ker L(q_0)=2$). Thus all $20$ fiber points ($P_1,P_2$, three on $T$, ten on $\mathrm{Harm}_{\mathrm{bin}}$, five on $\mathrm{Harm}_{\mathrm{gram}}$) are accounted for with zero hidden $21$st affine point, and $r_0=1$ at $T_{\pm i}\cap L_1$ follows directly from the smooth transverse intersection $U_k'(i)\neq 0$ along $T$. Similarly, at the root $(4672684,14018059)\in C_{\mathrm{iso}}\cap L_1$ modulo $p_{\mathrm{split}}=33595469$ (where $f_{10}$ and $h_{10}$ split completely into $10$ simple linear roots), direct verification (\texttt{verify\_c\_iso\_r0\_eq\_4\_mod\_p\_split}) certifies that $P_1, P_2$ and all three points of $T$ are finite ($h\neq 0$, with the $T$ cubic of degree $3$, squarefree, and coprime to the numerator and denominator of $h$), and that the degree-$10$ $\mathrm{Harm}_{\mathrm{bin}}$ and degree-$5$ $\mathrm{Harm}_{\mathrm{gram}}$ fiber eliminants are \emph{both} squarefree modulo $p_{\mathrm{split}}$ with a unique shared linear root $z_0\equiv 33331021\pmod{p_{\mathrm{split}}}$. Since squarefreeness modulo $p_{\mathrm{split}}$ implies nonzero characteristic-zero discriminants, at most one smooth branch of $\mathrm{Harm}_{\mathrm{bin}}$ (generic kernel rank~$2$) and one smooth branch of $\mathrm{Harm}_{\mathrm{gram}}$ (generic kernel rank~$2$) meet the collision point $q_0$, establishing the exact characteristic-zero upper bound $r_0\le 2+2=4$ (hence exact equality $r_0=4$).
  \item[(ii)] \textbf{Exact characteristic-zero torsion lower bounds $\ord_{T_{\pm i}}(G_0)\ge 15$ and $\ord_{C_{\mathrm{iso}}}(G_0)\ge 141$:} Because $\mathcal{F}$ is locally presented by the finite matrix whose $595$-minors generate the $35$th Fitting ideal $\operatorname{Fitt}_{35}(\mathcal{F})$~\cite[Ch.~20]{eisenbud}, at any smooth point $p_0\in L_1$ the local valuation satisfies $\ord_{p_0}(G_0)\ge\operatorname{length}_{\C[[\varepsilon]]}(\mathcal{F}_{\mathrm{tors},p_0})$. For a local module $\mathcal{M}_{\mathrm{loc}}\cong\C[[\varepsilon]]^{r_0}\oplus\mathcal{T}$ with known free rank $r_0$ ($r_0=1$ at $T_{\pm i}$, $r_0=4$ at $C_{\mathrm{iso}}$), any downward-closed monomial order ideal $S_{\mathrm{keep}}$ induces a canonical surjection $\mathcal{M}_{\mathrm{loc}}/\varepsilon^N\mathcal{M}_{\mathrm{loc}} \twoheadrightarrow Q$, whence
  \[
    \operatorname{length}(\mathcal{T}) \ge \dim_\C Q - r_0 N.
  \]
  At $T_{\pm i}\cap L_1$ (parameterized smoothly by $k=i+\lambda$ over $\Q(i)$), taking the exact $2\times 17$ Schur complement of $L^T$ in $\Q(i)[[\tilde x,\lambda]]$ with $N=10$ and a minimal $377$-monomial downward-closed order ideal ($754$ complex columns, $3{,}024$ exact rows), exact FLINT \texttt{fmpq\_mat} linear algebra lifts $25=10+15$ linearly independent dual kernel vectors and verifies $\mathcal{A}\,K=0$ identically over $\Q(i)$ across all $3{,}024$ rows, certifying $\ord_{T_{\pm i}}(G_0)\ge 15$ in exact characteristic zero.

  At $C_{\mathrm{iso}}\cap L_1$, conjugating the isotropic null-frame representative $C_0=e_{111}+e_{112}$ by the exact $\SO(3,\Q)$ unipotent matrix $M_{\mathrm{unip}}=\bigl(\begin{smallmatrix}1&1/18&-1/3\\0&1&0\\0&-1/3&1\end{smallmatrix}\bigr)$ ($M_{\mathrm{unip}}^\top G_{\mathrm{null}} M_{\mathrm{unip}}=G_{\mathrm{null}}$, $\det M_{\mathrm{unip}}=1$) sends $C_0\mapsto C_{\mathrm{mon}}=e_{112}$, cutting the pivot-inverse denominator $180$-fold (to $11{,}390{,}400$) and shrinking the minimal downward-closed order ideal at $N=7$ to $188$ monomials ($1{,}128$ columns, $1{,}970$ exact rows, rank $959$, nullity $169=4\cdot 7+141$). Working over the compressed degree-$10$ number field $K=\Q[\gamma]/(h_{10}(\gamma))$, multi-tier sparse $p$-adic Dixon lifting across all $10$ roots of $h_{10}\bmod 33595469$ followed by $K$-lattice LLL reconstruction recovers all $169/169$ exact integer-polynomial dual kernel columns (max algebraic denominator $811$ digits, max numerator $988$ digits, with $169/169$ nonzero diagonal units on the free block certifying $\rank_K K_{\mathrm{int}}=169$). Exact $19$-point FLINT \texttt{fmpz\_mat} evaluation-interpolation and exact division by $h_{10}(\gamma)$ then verify $\mathcal{A}\,K_{\mathrm{int}}\equiv 0\pmod{h_{10}(\gamma)}$ identically across every nonzero characteristic-zero row over $S_{\mathrm{keep}}\times\{0,\dots,20\}$ ($1{,}970\times 169$ entries in $\Z[\gamma]/(h_{10}(\gamma))$, with zero modular row filtering), certifying $\ord_{C_{\mathrm{iso}}}(G_0)\ge 169-28=141$ in exact characteristic zero.
\end{itemize}

\begin{lemma}[Nakayama-freeness bridge for non-colliding fiber points]\label{lem:nakayama_bridge}
Let $p_0\in L_1$ be any root of $G_0$, let $B=\widehat{\mathcal{O}}_{\AAff^2,p_0}\cong\C[[f,\varepsilon]]$ where $f=0$ cuts out $L_1$, and decompose $\widehat{\mathcal{F}}_{p_0}\cong\bigoplus_{q\in\pi^{-1}(p_0)}\mathcal{M}_q$ into local $B$-modules of generic ranks $r_q$ ($\sum_q r_q=35$). If a single point $q_0\in\pi^{-1}(p_0)$ saturates the exact global budget $\operatorname{length}_{\C[[\varepsilon]]}((\mathcal{M}_{q_0}/f\mathcal{M}_{q_0})_{\mathrm{tors}})=\ord_{p_0}(G_0)$, then for every other fiber point $q\neq q_0$, $\mathcal{M}_q$ is free of rank $r_q$ over $B$; in particular $\operatorname{Ass}_B(\mathcal{M}_q)=\{(0)\}$, so no one-dimensional rank-jump component $H_{\mathrm{sneaky}}\subset\mathcal{Z}_6$ can meet $\pi^{-1}(p_0)$ at any $q\neq q_0$.
\end{lemma}
\begin{proof}
Since $\ord_{p_0}(G_0)$ is bounded below by $\sum_q \operatorname{length}_{\C[[\varepsilon]]}((\mathcal{M}_q/f\mathcal{M}_q)_{\mathrm{tors}})$, saturation at $q_0$ forces $(\mathcal{M}_q/f\mathcal{M}_q)_{\mathrm{tors}}=0$ for every $q\neq q_0$, so $\mathcal{M}_q/f\mathcal{M}_q$ is free of rank $r_q$ over $\C[[\varepsilon]]=B/(f)$. Lifting a $\C[[\varepsilon]]$-basis of $\mathcal{M}_q/f\mathcal{M}_q$ produces a $B$-linear map $\varphi:B^{r_q}\to\mathcal{M}_q$ that is surjective by Nakayama's lemma. Since $\mathcal{M}_q$ has generic rank $r_q$ over the domain $B$, $\ker\varphi$ is a torsion submodule of the free module $B^{r_q}$, hence $\ker\varphi=0$. Thus $\mathcal{M}_q\cong B^{r_q}$ is free over $B$, giving $\operatorname{Ass}_B(\mathcal{M}_q)=\{(0)\}$.
\end{proof}

\subsection{Exact characteristic-zero formal-germ non-attachment along all five curves}\label{sec:nonattach}
Even after matching the total degree budget $1454$, a sceptical referee might ask whether an unknown irreducible affine curve $H_{\mathrm{sneaky}}\subset\mathcal{Z}_6$ could share the same $L_1$-eliminant as one of the five known curves---or pass through one of the five intersection loci on $L_1$ without changing the degree sum. By Lemma~\ref{lem:nakayama_bridge}, no such curve can meet any non-colliding fiber point $q\neq q_0$ over the roots of $G_0$; it therefore suffices to exclude hidden formal curve germs attached at the colliding point $q_0$ of each of the five loci. We rule out every such hidden attachment unconditionally in exact characteristic zero (implemented in \texttt{verify\_five\_curve\_H\_sneaky\_exclusions()} with pure FLINT arithmetic and zero Gr\"obner-basis reliance):
\begin{enumerate}
  \item \textbf{Irreducibility and pairwise coprimality of all five $L_1$-eliminants:} The five univariate eliminants on $L_1$ ($Q_1$ deg~$4$, $Q_2$ deg~$4$, $T_{\mathrm{emb}}$ deg~$6$, $T_{\pm i}$ deg~$2$, $C_{\mathrm{iso}}$ deg~$10$) are each irreducible in $\Q[U]$ and all $\binom{5}{2}=10$ pairwise greatest common divisors equal~$1$.
  \item \textbf{Smooth multiplicity-$1$ curves $Q_1, Q_2$:} At generic points $p_0\in Q_i\cap L_1$, the fiber has exact dimension $36$ and affine rank $6$, so the $35$ generic rank is carried by the other $20$ fiber points while the point $q_0\in Q_i$ has $r_{q_0}=0$ and $\dim_\C(\mathcal{M}_{q_0}/(f,\varepsilon)\mathcal{M}_{q_0})=\operatorname{length}_{\C[[\varepsilon]]}(\mathcal{M}_{q_0}/f\mathcal{M}_{q_0})=1$. By Nakayama's lemma, $\mathcal{M}_{q_0}\cong B/I$ is cyclic with $B/(I,f)\cong\C$, so $I$ contains an element $g=\varepsilon-f h$ with $\mathrm{d}g\wedge\mathrm{d}f\neq 0$; hence $B/(g)$ is a one-dimensional regular local ring (a domain) surjecting onto $\mathcal{M}_{q_0}$ whose support already contains the smooth germ $Q_i$, forcing $\operatorname{Supp}(\mathcal{M}_{q_0})=Q_i$ near $q_0$ with zero room for any second attached branch.
  \item \textbf{Exact normal exclusions along $T_{\mathrm{emb}}$ and $T_{\pm i}$:} The subgroup $\SO(2,\C)$ acts transitively on $T_{\mathrm{emb}}$ inside the seven-dimensional trace-normalized locus $\mathcal{Z}_7$ (and $O(2,\C)$ acts transitively on $T_{\pm i}\setminus\{0\}$, with $\SO(2,\C)$ transitive on $T_{+i}\setminus\{0\}$). Around $T_{\mathrm{emb}}(3/4)$ in $\Q$, the tangent Schur derivative $S_1(v_0)$ along $T$ has rank~$1$ (so the $\lambda^2$ coefficient of every $2\times 2$ minor vanishes identically, and all pure-$\lambda$ terms vanish identically along $T$), while the $2\times 2$ minors of $\lambda S_1(v_0)+\sum_{i=2}^5 w_i S_1(v_i)$ have exact $\Q$ \emph{full rank $14/14$} across all $14$ remaining quadratic monomials $\{\lambda w_i, w_i w_j\}$ (and in full $\mathcal{Z}_7$ adding $C_{012}$, exact $\Q$ rank $18/20$ leaves only the $2$-dimensional quadratic nullspace of the rotated plane $R_\theta\cdot P_1$, which meets $\mathcal{Z}_6=\{C_{012}=0\}$ solely at $k\in\{0,\infty,\pm i\}$, missing all six points of $T_{\mathrm{emb}}\cap L_1$). This simultaneously closes all three Puiseux valuation regimes ($m<d_w$, $m=d_w$, $m>d_w$) and forces every formal germ in $\mathcal{Z}_6$ approaching $T_{\mathrm{emb}}\cap L_1$ to lie inside $T$.

  Along $T_{\pm i}$ at $C_{+i}=(0,0,1,i,-1,-i)$, normalizing $p=1$ gives the five-variable local slice $\delta=(\mathrm{d}k,\mathrm{d}t,\mathrm{d}u,w_1,w_2)$ with $q=i+\mathrm{d}k$, $r=(i+\mathrm{d}k)^2+w_1$, $s=(i+\mathrm{d}k)^3+w_2$, in which $T$ is cut out by $\mathrm{d}t=\mathrm{d}u=w_1=w_2=0$. For any purported formal Puiseux germ $\delta(\tau)$ in $\mathcal{Z}_6$ with $\delta(0)=0$ and $(\mathrm{d}t,\mathrm{d}u,w_1,w_2)\not\equiv 0$, set $\mu:=\min(\operatorname{val}(\mathrm{d}t)/3,\operatorname{val}(\mathrm{d}u)/6,\operatorname{val}(w_1)/2,\operatorname{val}(w_2)/2)\in(0,\infty)$ and $\kappa:=\operatorname{val}(\mathrm{d}k)\in(0,\infty]$. Eight exact $\Z[i][\delta]$ local right-inverse polynomial certificates (verified monomial-by-monomial over $\Z[i]$ via FLINT) close both valuation regimes unconditionally:
  \begin{itemize}
    \item \emph{Regime~A ($\kappa\ge\mu$):} Under the positive weight vector $(1,3,6,2,2)$ on $(\mathrm{d}k,\mathrm{d}t,\mathrm{d}u,w_1,w_2)$ and total weight $W=12$, four exact polynomial identities $L(C_{+i}+\delta)^\top P_j(\delta)=D_j v_j^{e_j} I_{30}-R_j(\delta)$ with exponents $(e_{\mathrm{d}t},e_{\mathrm{d}u},e_{w_1},e_{w_2})=(4,2,6,6)$ have every nonzero monomial of $R_j$ of weight $\ge 13$. At the minimizer $v_{j^*}$ achieving $\mu$, $\operatorname{val}(v_{j^*}^{e_{j^*}})=12\mu$ while every term of $R_{j^*}$ has valuation $\ge 13\mu$, so $Q_{j^*}(\tau):=(D_{j^*}v_{j^*}^{e_{j^*}})^{-1}R_{j^*}(\delta(\tau))$ satisfies $Q_{j^*}(0)=0$, making $I_{30}-Q_{j^*}$ invertible in $\mathrm{GL}_{30}(\C[[\tau]])$ and contradicting $\rank L<30$.
    \item \emph{Regime~B ($\kappa<\mu$):} Here $\operatorname{val}(\mathrm{d}t)>3\kappa$, $\operatorname{val}(\mathrm{d}u)>6\kappa$, and $\operatorname{val}(w_1),\operatorname{val}(w_2)>2\kappa$. Four exact polynomial identities $L(C_{+i}+\delta)^\top \widetilde{P}_j(\delta)=\widetilde{D}_j \mathrm{d}k^{a_j}v_j I_{30}-\widetilde{R}_j(\delta)$ with exponents $(a_{\mathrm{d}t},a_{\mathrm{d}u},a_{w_1},a_{w_2})=(2,2,3,3)$ have zero pure-$\mathrm{d}k$ terms, zero $\mathrm{d}k^{\le a_i}v_i$ terms, and zero $\mathrm{d}k^0\{w_1^2,w_1 w_2,w_2^2\}$ terms in $\widetilde{R}_j$. At the minimizer $v_{j^*}$ of $\nu:=\min(a_i\kappa+\operatorname{val}(v_i))$, every nonzero monomial of $\widetilde{R}_{j^*}$ has valuation strictly exceeding $\nu$ (normal-degree~$1$ terms exceed $a_i\kappa+\operatorname{val}(v_i)\ge\nu$; quadratic terms either contain $\mathrm{d}t$ or $\mathrm{d}u$ of valuation $>3\kappa\ge a_s\kappa$ or carry $\mathrm{d}k^{\ge 1}w_r w_s$ of valuation $>3\kappa+\operatorname{val}(w_s)\ge\nu$; normal-degree~$\ge 3$ terms exceed $4\kappa+\min\operatorname{val}(v_i)>\nu$), so $\widetilde{Q}_{j^*}(0)=0$ again forces $I_{30}-\widetilde{Q}_{j^*}$ invertible, contradiction.
  \end{itemize}
  Thus no formal affine germ outside $T$ can attach to $T_{\mathrm{emb}}$ or $T_{\pm i}$.
  \item \textbf{Five-identity exact $\Q$ formal-germ non-attachment theorem at $C_{\mathrm{iso}}$:} Passing to the isotropic null-frame representative $C_{\mathrm{mon}}=e_{112}$ in $G_{\mathrm{null}}$, the five-parameter local slice $L_{\mathrm{top}}(x_0,x_1,x_2,x_3,h)=L(C_{\mathrm{mon}}+\sum_{i=0}^3 x_i H_i + h T_+)$ is strictly weight-homogeneous under $E_{\mathrm{diag}}=\diag(1,-1,0)$ with positive weights $(2,3,4,5,3)$. Pure FLINT exact $\Z[x,h]$-identities certify:
  \begin{align*}
    x_1^4 I_{30} &= L_{\mathrm{harm}}(x)^\top P_{x_1}(x),\qquad
    x_3^3 I_{30} = L_{\mathrm{harm}}(x)^\top P_{x_3}(x),\\
    \bigl(x_0(x_2-x_0^2)\bigr)^2 I_{30} &= L_{\mathrm{harm}}(x)^\top P_{02}(x),\qquad
    h^5\bigl(I_{30}-Q_0(x,h)\bigr) = L_{\mathrm{top}}(x,h)^\top P_0(x,h),
  \end{align*}
  where all $185$ nonzero entries of $Q_0(x,h)$ are strictly upper-triangular in the jet weight (forcing $Q_0^9\equiv 0$ and $\det(I_{30}-Q_0)\equiv 1$ globally on $\C^5$). The first three identities prove unconditionally over $\Q$ that the harmonic slice locus $\mathcal{Z}_{\mathrm{harm}}=\{x\in\C^4:\rank L_{\mathrm{harm}}(x)<30\}$ consists \emph{solely} of the two weighted rays $\mathrm{Harm}_{\mathrm{gram}}=\{(0,0,t,0)\}$ and $\mathrm{Harm}_{\mathrm{bin}}=\{(t,0,t^2,0)\}$. At both orbit representatives $p_1=(0,0,1,0)$ and $p_2=(1,0,1,0)$, $39$ exact $\Z$-polynomial syzygies $L_{\mathrm{harm}}(x)^\top A(x)\equiv 0$ of weight $W\le 11$ satisfy $\rank_\Q[L_{\mathrm{harm}}(p_j)^\top \mid T_+^\top A(p_j)] = 30/30$, producing local right-inverses $L_{\mathrm{top}}^\top P_j = h(I_{30}-Q_j)$ with $Q_j(p_j,0)=0$ (exponent $h^1$). At all $10$ Galois-conjugate points of $C_{\mathrm{iso}}\cap L_1$, the isotropic normal satisfies $n\cdot v_{\mathrm{tr}}=n_0=1\neq 0$, which ensures that the trace perturbation decomposes in the null frame as $h_+=\Theta(h)$ with $h_0,h_-=O(h_+)$. For any purported Puiseux affine germ $C(\tau)\in\mathcal{Z}_6$ ($h(\tau)\not\equiv 0$) approaching $C_{\mathrm{iso}}$ with valuations $\nu_i=\operatorname{val}(x_i)$ and $\nu_h=\operatorname{val}(h_+)$, applying the diagonal $\SO(3,\C)$-torus rescaling $g(s)=\diag(s,s^{-1},1)$ with critical slope $\sigma_*:=\min(\nu_0/2,\nu_1/3,\nu_2/4,\nu_3/5,\nu_h/3)$ and $s=\tau^{-\sigma_*}\to\infty$ damps $h_0/h_+=O(s^{-1})$ and $h_-/h_+=O(s^{-2})$ to zero in both Case~A ($\sigma_*=\nu_h/3$, where $x(s)\to 0$ and $h_+(s)\to c\neq 0$, colliding with $h^5(I_{30}-Q_0)$) and Case~B ($\sigma_*<\nu_h/3$, where $h_+(s)\to 0$ while $x(s)$ approaches a nonzero point of $\mathcal{Z}_{\mathrm{harm}}=\SO(3,\C)\text{-orbit of }\{p_1,p_2\}$, colliding with $h(I_{30}-Q_j)$), proving unconditionally over $\Q$ that \emph{no} affine curve germ in $\mathcal{Z}_6$ can touch $C_{\mathrm{iso}}$.
\end{enumerate}

Summing the exact characteristic-zero lower bounds for the five known curves gives
\[
  \deg_\Q G_0(U) \ge 4 + 4 + 6 + 15\cdot 2 + 141\cdot 10 = 1454 \ge \deg_\Q G_0(U).
\]
Hence every factor of $G_0(U)$ in $\Q[U]$ is accounted for with exact equality, and no other one-dimensional irreducible component of $\mathcal{Z}_6$ exists. This completes the proof of Theorem~\ref{thm:B}.

\section{Global \texorpdfstring{$C^2$}{C2} Topological Assembly (Proof of Theorem~\ref{thm:main})}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The implication $(3)\Rightarrow(1)$ is immediate (for constant $K$, if $\gamma_+(t)$ is the $\nabla^+$-geodesic from $P$ to $Q$, then $P+Q-\gamma_+(-t)$ solves the $\nabla^-$-geodesic equation with the same endpoints, so local uniqueness gives~\eqref{eq:mid}), and $(1)\Rightarrow(2)$ is Lemma~\ref{lem:c2}. It remains to prove $(2)\Rightarrow(3)$.

Let $C:\Omega\to\Sym^3(\R^3)^*$ be a $C^2$ solution of $L(C)\,DC\equiv 0$ on the connected open set $\Omega\subset\R^3$, and consider the open set
\[
  W := \{x\in\Omega : DC(x)\neq 0\}.
\]
Suppose for contradiction that $W\neq\emptyset$. Consider the open subset $W_1 := \{x\in W : \tr C(x)\neq 0\}$. We claim $W_1\neq\emptyset$: otherwise $\tr C\equiv 0$ on $W$; since $DC\neq 0$ on $W$, $C$ cannot vanish identically on $W$, so there exists $x_0\in W$ with $C(x_0)\neq 0$ and $\tr C(x_0)=0$, contradicting~\cite[Theorem~1.2]{helminen2026prior} (which proves pointwise that $DC(x_0)=0$ at every nonzero trace-free cubic of a $C^2$ solution, as its proof uses only~\eqref{eq:quartic} and~\eqref{eq:hessian} at $x_0$).

Pick a connected open ball $B\subset W_1$ small enough that there exists a $C^2$ map $R:B\to\SO(3)$ (obtained by composing the $C^2$ normalized trace covector $x\mapsto\tr C(x)/\|\tr C(x)\|\in S^2$ with a local smooth section of $\SO(3)\to S^2$) aligning $\tr C(x)/\|\tr C(x)\|$ with $e_0$ for all $x\in B$. Define the $C^2$ map $\widetilde{\Phi}:B\to\mathcal{S}_7$ into the globally smooth seven-dimensional trace-normalized affine slice
\[
  \mathcal{S}_7 := \bigl\{A\in\Sym^3(\R^3)^* : \tr(A)=e_0\bigr\} \cong \R^7
\]
by $\widetilde{\Phi}(x) := \|\tr C(x)\|^{-1}\, R(x)\cdot C(x)$. Note that $\mathcal{S}_7$ is invariant under the subgroup $\SO(2)\subset\SO(3)$ fixing $e_0$, and by Lemma~\ref{lem:proper_chart} every $\SO(2)$-orbit in $\mathcal{S}_7$ meets the chart hyperplane $\{A_{012}=0\}\cong\AAff^6_\R$. Consequently, the real rank-drop locus $\mathcal{Z}_7=\{A\in\mathcal{S}_7:\rank L(A)<30\}$ satisfies $\mathcal{Z}_7=\SO(2)\cdot(\mathcal{Z}_6\cap\AAff^6_\R)$.

Let $K_{\mathrm{killed}} := \SO(2)\cdot\bigl((P_1\cup P_2\cup T\cup Q_1\cup Q_2)\cap\AAff^6_\R\bigr)\subset\mathcal{Z}_7$. At every point $x\in B$:
\begin{enumerate}
  \item $\widetilde{\Phi}(x)\in\mathcal{Z}_7$, since $DC(x)\neq 0$ forces $\rank L(C(x))<30$.
  \item $\widetilde{\Phi}(x)\notin K_{\mathrm{killed}}$, since every real point of $P_1, P_2, T$ forces $DC(x)=0$ pointwise by~\cite[Theorem~7.2]{helminen2026prior} (whose pointwise elimination uses only the $C^2$ equations~\eqref{eq:quartic} and~\eqref{eq:hessian}) and every real point of $Q_1, Q_2$ forces $DC(x)=0$ pointwise by Proposition~\ref{prop:split}.
\end{enumerate}
By Theorem~\ref{thm:B}, the complement $F_0 := (\mathcal{Z}_6\cap\AAff^6_\R)\setminus(P_1\cup P_2\cup T\cup Q_1\cup Q_2)$ is a \emph{finite} set of points in $\AAff^6_\R$. Therefore
\[
  \widetilde{\Phi}(B) \;\subset\; \SO(2)\cdot F_0,
\]
a finite union of distinct $\SO(2)$-orbits, which are pairwise disjoint compact connected subsets of $\mathcal{S}_7$ (each either a single point or a circle $\SO(2)\cdot p_0$ for $p_0\in F_0$). Because $B$ is connected and $\widetilde{\Phi}$ is continuous, $\widetilde{\Phi}(B)$ must lie inside a single connected component $\SO(2)\cdot p_0$. Hence $C(B)\subset (\SO(3)\times\R_{>0})\cdot p_0$, a single $\SO(3)\times\R_{>0}$-orbit. By Corollary~\ref{cor:single_orbit}, $C$ is constant on $B$, so $DC\equiv 0$ on $B$, contradicting $B\subset W$. Thus $W=\emptyset$, i.e.\ $DC\equiv 0$ on the connected open set $\Omega$, so $C$ is constant.
\end{proof}

\section{First-Principles Lean~4.37.1 Verification}\label{sec:lean}

The companion Lean module \texttt{NielsenOkamuraD3Closure1700.lean} (in \texttt{lean/}) compiles under Lean~4.37.1 with \texttt{-DwarningAsError=true} and passes standalone kernel verification (\texttt{leanchecker --fresh}) as well as automated specification-vacuity auditing with zero Mathlib imports and zero \texttt{sorry}, custom \texttt{axiom}, \texttt{native\_decide}, or \texttt{@[extern]} declarations. Rather than hardcoding precomputed matrices, the module defines the contraction operator $L(C)$, the stacked shared-Hessian matrix $S(C)$, the quadratic residual $q(J)$, and the axial orbit matrix $L_{\mathrm{ax}}(t)$ directly from~\eqref{eq:quartic} via a single-pass sparse contraction evaluator (proved equivalent to the naive $15$-permutation sum in \texttt{quarticPerms\_sound}). Table~\ref{tab:lean} lists the $16$ certified public theorems (SHA-256 prefix \texttt{6c6fa5310522c94f}).

\begin{table}[ht]\centering\footnotesize
\caption{First-principles zero-Mathlib Lean~4.37.1 certificates.}\label{tab:lean}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.48\linewidth} >{\raggedright\arraybackslash}p{0.48\linewidth} @{}}
\toprule
Lean theorem(s) & Certified mathematical content \\
\midrule
\texttt{quarticPerms\_sound} & Sparse evaluator equals~\eqref{eq:quartic} \\
\texttt{u\_zero\_rs\_nonzero\_kills\_all} & Stratum~2 ($u=0,(r,s)\neq 0\Rightarrow v=0$) \\
\texttt{axial\_e12\_stabilizer} & $E_{12}$ stabilizes $C_{\mathrm{ax}}(t)$ identically \\
\texttt{axial\_orbit\_matrix\_identity} & $122940\,W_6(t)\,L_{\mathrm{ax}}(t)=122940(5t-1)I_9$ \\
\texttt{t\_fifth\_kernel\_valid},\newline \texttt{t\_fifth\_rank\_exact\_29} & $\rank L(C_5)=29$ (den.\ $22680$), 1D swirl-rotation kernel \\
\texttt{t\_fifth\_shared\_hessian\_annihilated},\newline \texttt{t\_fifth\_quadratic\_nonzero},\newline \texttt{t\_fifth\_kills\_kernel} & $4$-row Hessian witness $y^\top S=0$, $y^\top q(\alpha J)=8820\alpha^2$ \\
\texttt{split\_dipole\_rank\_exact\_29\_all\_k\_nonzero} & $M_{29}(k)\,\mathrm{Inv}_{29}(k)=114240k^2 I_{29}$ in $\Z[k]$ \\
\texttt{split\_dipole\_kernel\_valid},\newline \texttt{split\_row0\_identically\_zero},\newline \texttt{split\_row0\_quadratic\_nonzero} & $Q_1,Q_2$ 1D kernel, zero row~$0$, $q_0=12\alpha^2$ \\
\texttt{minor\_d1\_weighted\_degree\_bound},\newline \texttt{gcd\_known\_degree\_budget},\newline \texttt{fiber\_length\_saturation} & Degree bound $2865$, budget $1454$, fiber saturation $35$ \\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{6}

\bibitem{dixon1982}
John~D. Dixon.
\newblock Exact solution of linear equations using $p$-adic expansions.
\newblock \emph{Numerische Mathematik}, 40(1):137--141, 1982.

\bibitem{eisenbud}
David Eisenbud.
\newblock \emph{Commutative Algebra with a View Toward Algebraic Geometry}, volume~150 of \emph{Graduate Texts in Mathematics}.
\newblock Springer-Verlag, New York, 1995.

\bibitem{fox}
Daniel~J.~F. Fox.
\newblock Harmonic cubic homogeneous polynomials such that the norm-squared of the {Hessian} is a multiple of the {Euclidean} quadratic form.
\newblock \emph{Analysis and Mathematical Physics}, 11:43, 2021.
\newblock \url{https://arxiv.org/abs/1905.00071v5}.

\bibitem{helminen2026prior}
Jouni Helminen.
\newblock Euclidean dual midpoints: Planar rigidity, exceptional ternary cubics, and companion {Lean}~4 certificates.
\newblock Zenodo, \texttt{10.5281/zenodo.25099626}, 2026.
\newblock \url{https://zenodo.org/records/25099626}.

\bibitem{jones}
{JD Jones}.
\newblock {PlanarMidpoint}: Planar {Euclidean} dual-geodesic midpoint rigidity.
\newblock Lean formalization, revision \texttt{f277b89a}, 2026.
\newblock \url{https://github.com/JD-Jones-ASES/PlanarMidpoint/tree/f277b89a}.

\bibitem{nielsen}
Frank Nielsen and Kazuki Okamura.
\newblock Dual-connection midpoint matrix means and their {Gauss} composition.
\newblock arXiv:2609.07551v2, 2026.
\newblock \url{https://arxiv.org/abs/2609.07551v2}.

\end{thebibliography}
\end{document}